\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A lower bound on mixing in critical FK percolation at q = 4 from the six-vertex height},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, mixing rate, six-vertex model, Gaussian free field, near-critical percolation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbf P}
\newcommand{\cC}{\mathcal C}
\newcommand{\cF}{\mathcal F}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pc}{p_c}
\DeclareMathOperator{\Cov}{Cov}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{A lower bound on mixing in critical FK percolation\\at \(q=4\) from the six-vertex height}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25645096}}

\begin{document}
\maketitle

\begin{abstract}
Consider critical FK percolation with cluster weight four on the square lattice. Wire the boundary of a square of radius \(n\) and ask how much this increases the probability of crossing the concentric square of radius \(\lfloor\eta n\rfloor\). We give a direct height proof that the lower limit as \(n\to\infty\) is at least \(c\sqrt\eta\) for every sufficiently small fixed \(\eta>0\). A two-sided estimate appears in the work of Chen et al. We take the cosine of \(\pi\) times the height averaged over each of two disks. The Gaussian free field limit gives a covariance of order \(\eta\). On the lattice we bound it by a constant times the square of the crossing probability difference. A single loop visiting both disks makes no contribution to the conditional covariance. This lower bound supplies the hypothesis of an earlier theorem on local mutual absolute continuity of near-critical and critical limits in the characteristic-length window.
\end{abstract}

\section{The crossing estimate and its application}

Write \(\Lambda_r(z)=z+([-r,r]^2\cap\Z^2)\), \(\Lambda_r=\Lambda_r(0)\), with all nearest-neighbour edges between their vertices. For cluster weight \(q=4\), the random-cluster law on a finite graph \(G\) with boundary partition \(\xi\) is
\[
 \phi^\xi_{G,p}(\omega)=\frac{1}{Z^\xi_{G,p}}
       \left(\frac{p}{1-p}\right)^{|\omega|}4^{k_\xi(\omega)} .
\]
Here \(\omega\) is the set of open edges, \(k_\xi\) counts components including isolated vertices after the identifications in \(\xi\), and \(Z^\xi_{G,p}\) is the sum of the weights. The free partition \(0\) leaves all boundary vertices separate and the wired partition \(1\) identifies them all. Write \(\phi_p\) for the unique plane law, \(\pc=2/3\) for the critical point and \(\phi=\phi_{\pc}\) \cite[Sections~1--2]{DM}.

Let \(\cC_r\) be the event of a left-to-right open crossing using only edges of \(\Lambda_r\). The path must join the two sides without using boundary identifications. For integers \(1\le r<R\) put
\begin{equation}\label{eq:def}
 D(r,R)=\phi^1_{\Lambda_R,\pc}(\cC_r)-\phi^0_{\Lambda_R,\pc}(\cC_r).
\end{equation}
This is the two-scale mixing rate \(\Delta_{\pc}(r,R)\) of Duminil-Copin and Manolescu \cite[Definition~1.5]{DM}. We set \(D(r,r)=1\) by convention.

\begin{theorem}\label{thm:main}
There exist \(c,\eta_0>0\) such that, for each fixed \(0<\eta<\eta_0\),
\begin{equation}\label{eq:main}
 \liminf_{n\to\infty} D(\lfloor\eta n\rfloor,n)\ge c\sqrt\eta .
\end{equation}
\end{theorem}

The scale at which the bound takes effect may depend on \(\eta\). An exponent \(1/2\) for the influence of the boundary on a single edge would allow subpower errors at both radii. It would give no control of those errors at a fixed ratio.

Chen, Duminil-Copin, He, Jacopin, Krachun, Manolescu and Xia \cite[p.~19, proof of (1.9)]{Chen} display both lower and upper bounds at this scale. Their crossing in (2.1) is in \([0,r]^2\), with a comparable difference for \(2r<R\). Indeed both differences are comparable to the ratio of the single-edge influences at \(R\) and \(r\), by \cite[Proposition~2.2]{Chen} and \cite[Theorem~1.6(ii) and Lemma~4.11]{DM}. Their argument also uses the six-vertex height and its Gaussian limit. It compares a four-point observable to connection probabilities for small balls. Another route appears in the proof of Liu, Wu and Zhuang \cite[proof of Theorem~1.8, p.~5 of the preprint]{LWZ}. Under their Conjecture~3.1 that proof displays the fixed-ratio estimate with exponent \(3\kappa/8-1\), equal to \(1/2\) at \(\kappa=4\). For convergence to the conformal loop ensemble at four with free boundary conditions in a square, see Avérous et al. \cite[Theorem~1.2]{ADHLM}.

Here we prove the lower bound directly with two smooth averages of the plane height. Averaging over the orientations of the loops makes each observable a function of the bonds. This function can still depend on distant bonds, which decide how the local pieces of loops are joined. The main estimate, Proposition~\ref{prop:patch}, bounds the covariance of two such functions by \(C D(r,n)^2\). It uses the gain of the four-arm probability over the mixing rate twice, once at each end. The remaining covariance, due to the orientations themselves, vanishes unless at least two loops visit both regions. We need neither of the preceding fixed-ratio estimates nor convergence of any connectivity event.

\subsection*{Local absolute continuity}
For a sufficiently small fixed \(\varepsilon>0\), let
\[
 L(p)=\inf\{R\in\Z_{\ge1}:\phi_p(\cC_R)\notin[\varepsilon,1-\varepsilon]\},
 \qquad \inf\varnothing=\infty ,
\]
as in \cite[Definition~1.2]{DM}. In particular \(L(\pc)=\infty\).
Let \(B_n=\{0,\ldots,n\}^2\). Choose one of the following settings for \(\PP_{n,p}\) and keep it fixed across parameters.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item the law on \(B_n\) with any boundary partition \(\xi_n\) independent of \(p\),
\item the law on the torus \((\Z/n\Z)^2\),
\item the restriction of \(\phi_p\) to the edges of \(B_n\).
\end{itemize}

\begin{corollary}\label{cor:local}
Suppose \(p_n\in(0,1)\), \(p_n\to\pc\) with no restriction on the sign of \(p_n-\pc\), and \(\sup_n n/L(p_n)<\infty\). Let \(S_n\) be a map from configurations to a fixed separable metric space, the same map for both parameters. Suppose that along a common subsequence the laws of \(S_n\) under \(\PP_{n,\pc}\) and \(\PP_{n,p_n}\) converge weakly to \(P^0\) and \(P^1\), respectively. Then the two limits are mutually absolutely continuous, with
\[
 \frac{\dd P^1}{\dd P^0}\in L^a(P^0),\qquad
 \frac{\dd P^0}{\dd P^1}\in L^a(P^1)\qquad(1\le a<\infty).
\]
\end{corollary}

\begin{proof}
Equation~\eqref{eq:def} is the crossing difference in \cite[(1.2)]{NC}. Equation~\eqref{eq:main} gives hypothesis (H4) there, with lattice radii rounded down. In particular, for every sufficiently large fixed integer \(m\), taking \(n=mr\) gives \(D(r,mr)\ge(c/2)m^{-1/2}\) for all sufficiently large \(r\), as used in \cite[Lemma~3.1]{NC}. The conclusion is the scaling-limit assertion of \cite[Theorem~1.5, referring to Theorem~1.2]{NC}.
\end{proof}

The corollary concerns limits in a bounded window. It gives neither existence nor uniqueness of a near-critical limit, and does not identify the window with a pure power of \(n\).

\section{Two local observations of the height}\label{sec:height}

Draw the medial lattice with vertices at bond midpoints. At each midpoint join the four incident half-edges in two pairs, passing on opposite sides of the open primal bond or, when it is closed, of the open dual bond. Resolve the turns into disjoint arcs. Under \(\phi\) the resulting loops are finite almost surely \cite[Lemma~3.2]{Reg}. Give each loop an independent fair orientation, conditional on the bonds. Write \(\E\) and \(\Cov\) for the joint law, and \(\E_\phi\) and \(\Cov_\phi\) for the bond law alone.

Take \(x=0\), \(y=(n,0)\). A local observation at \(z=x,y\) is a real function of the oriented medial edges in \(z+[-s/2,s/2]^2\), bounded by one in absolute value. The following estimate will be proved in Section~\ref{sec:cov}.

\begin{proposition}\label{prop:patch}
For integers \(s\ge100\) and \(n\ge256s\), let \(A,B\) be the conditional expectations given the bonds of local observations at \(x,y\), respectively. Then
\[
 |\Cov_\phi(A,B)|\le C D(s,n)^2 .
\]
The constant is independent of \(s,n\) and the two observations.
\end{proposition}

We first construct observations whose covariance can be computed in the limit. We will use Proposition~\ref{prop:patch} together with the bound
\begin{equation}\label{eq:two}
 \phi(\text{at least two distinct loops meet both squares of radius }s/2)
 \le C D(s,n)^2 ,
\end{equation}
proved in Section~\ref{sec:annulus}.

\subsection{The neutral height limit}

The height rises by one on crossing an oriented edge from right to left. The ice rule, two arrows in and two out at each medial vertex, makes the height differences well defined. Give the face at the primal origin height zero. All faces at primal vertices then have even height.

Set \(\delta=1/n\). In coordinates of mesh \(\delta\) on the primal lattice use the map
\[
 g_\delta(z)=S(z)-(\delta/2,\delta/2),\qquad S(z_1,z_2)=(z_1-z_2,z_1+z_2).
\]
The medial vertices become \(\delta\Z^2\) and the medial edges have length \(\delta\). A primal vertex \(\delta(i,j)\) becomes the centre of the face with lower-left indices \((i-j-1,i+j-1)\), of even sum. Extend the height to \(h_\delta\) constant on each half-open face \(\delta([k,k+1)\times[l,l+1))\).

By the Baxter--Kelland--Wu correspondence \cite{BKW}, in its plane form \cite[Sections~2--3, especially Lemma~3.4]{Reg}, the arrows have the slope-zero six-vertex law with weights \(a=b=1,\ c=2\), hence anisotropy \(-1\). This is the law in \cite[Theorem~2.2]{DKLM}, obtained on balanced even tori by sending the length to infinity before the circumference. The finite boxes of \eqref{eq:def} impose no boundary condition on this height.

For every fixed real \(F\in C_c^\infty(\R^2)\) of integral zero we use
\begin{equation}\label{eq:gff}
 \lim_{\delta\downarrow0}\E\exp\left(\ii\int Fh_\delta\right)
 =\exp\left(\frac{1}{2\pi^2}
 \iint F(z)F(w)\log|z-w|\,\dd z\,\dd w\right).
\end{equation}
This is precisely the smooth neutral case of Duminil-Copin, Kozlowski, Lammers and Manolescu \cite[Definitions~2.5--2.7 and Theorem~2.8]{DKLM}, mode (ii), at \(c=2\). The Green kernel is \(-\log|z-w|/(2\pi)\), the variance multiplier is \(2/\pi\), and the absolute logarithmic energy is finite by local integrability. Appendix~\ref{app:sources} gives details on the endpoint inputs. No uniformity in the test function is required.

\subsection{Removing the nonzero total charges}

\begin{lemma}\label{lem:vanish}
If \(F\in C_c^\infty(\R^2)\) is real and \(\int F=m\pi\) for a nonzero integer \(m\), then
\[
 \lim_{n\to\infty}\E\exp\left(\ii\int Fh_{1/n}\right)=0.
\]
\end{lemma}

\begin{proof}
Put \(e=(1,1)\), fix positive integers \(M,T\), and set
\[
 F_j(z)=F(z-jTe),\qquad Z_j=\exp\left(\ii\int F_jh_{1/n}\right)
 \quad(0\le j<M).
\]
Translation by \(jTe\) corresponds to translation by \(jTn\) primal sites horizontally. Recentring at the translated primal vertex changes the height by an even integer. The phases are unchanged by this addition, so stationarity gives \(\E Z_j=\E Z_0\). Thus
\[
 |\E Z_0|^2\le\E\left|\frac1M\sum_j Z_j\right|^2
 =\frac1M+\frac1{M^2}\sum_{j\ne k}\E[Z_j\overline{Z_k}].
\]
Each off-diagonal term has limit \eqref{eq:gff} for \(F_j-F_k\). Its cross integral \(\iint F_j(z)F_k(w)\log|z-w|\,\dd z\,\dd w\) is \((m\pi)^2\log T+O(1)\) as \(T\to\infty\) for fixed distinct \(j,k\), by compact support. The two self integrals are constant. Hence the limiting exponent is \(-m^2\log T+O(1)\). Take the upper limit in \(n\), then send \(T\) to infinity and finally \(M\) to infinity.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main} given the lattice bounds}

Fix \(0<\eta<1/1024\), \(s=\lfloor\eta n\rfloor\) and \(\rho=\eta/32\). Choose a nonnegative smooth probability density \(f\) supported in the unit disk and put
\[
 f_0(z)=\rho^{-2}f(z/\rho),\qquad f_1(z)=f_0(z-e),\qquad
 H_j=\pi\int f_jh_{1/n},\qquad Y_j=\cos H_j .
\]
By Lemma~\ref{lem:vanish}, \(\E Y_0,\E Y_1\) and \(\E\cos(H_0+H_1)\) tend to zero. Define
\[
 I_f=\iint f(u)f(v)\log|u-v|\,\dd u\,\dd v,\qquad
 J_\rho=\iint f(u)f(v)\log|e+\rho(u-v)|\,\dd u\,\dd v .
\]
For \(F=\pi(f_0-f_1)\) in \eqref{eq:gff} the two self integrals are each \(\pi^2(\log\rho+I_f)\) and the cross terms sum to \(-2\pi^2J_\rho\). Since the distance in \(J_\rho\) is between \(\sqrt2-2\rho\) and \(\sqrt2+2\rho\), the cosine product identity gives
\begin{equation}\label{eq:lower}
 \lim_{n\to\infty}\Cov(Y_0,Y_1)
 =\frac12\lim_{n\to\infty}\E\cos(H_0-H_1)
 =\frac{\rho}{2}\exp(I_f-J_\rho)\ge c_1\eta ,
\end{equation}
with \(c_1>0\) independent of \(\eta\).

Each \(Y_j\) is a local observation for all sufficiently large \(n\) at fixed \(\eta\). Indeed, subtract the height at its own primal centre \(x\) or \(y\), which changes \(H_j\) by a multiple of \(2\pi\). Join that face to each sampled face by a shortest coordinate path in the face graph. The displacement of the centre from the centre of the density is \((-\delta/2,-\delta/2)\), so at most \(2\rho n+4\) steps suffice. Applying \(S^{-1}\) does not increase this bound, and the edges crossed, including their endpoints, lie within radius \(s/2\) in primal units.

Given the bonds, each \(H_j\) modulo \(2\pi\) is therefore a real linear combination of finitely many independent fair loop signs. If no loop meets both squares, \(Y_0,Y_1\) are conditionally independent. If just one loop meets both, fix its sign \(\sigma\). Now the remaining signs are disjoint. For either phase the average over those signs is
\[
 \E\left[\cos\left(b\sigma+\sum_\ell b_\ell\sigma_\ell\right)
        \,\middle|\,\omega,\sigma\right]=\cos(b)\prod_\ell\cos(b_\ell),
\]
independent of \(\sigma\). The conditional covariance given \(\omega\) is again zero. In all other cases its absolute value is at most two. Thus \eqref{eq:two} bounds its mean absolute value by \(C D(s,n)^2\). Proposition~\ref{prop:patch} gives the same bound for the covariance of the conditional means. Total covariance yields
\[
 |\Cov(Y_0,Y_1)|\le C D(s,n)^2 .
\]
Combining this with \eqref{eq:lower} and \(D\ge0\) by boundary comparison proves \eqref{eq:main}. \qed

\section{What the bonds in an annulus determine}\label{sec:annulus}

\subsection{Mixing and four arms}

All probabilities in the rest of the proof are for the critical plane bond law \(\phi\). Constants denoted by \(C\) may change from line to line. Write \(\pi_4(i,j)\) for the probability of four disjoint arms across the square annulus from radius \(i\) to \(j\), alternating in cyclic order between primal open and dual open. We use the journal version of \cite[Theorem~1.6(ii), (iv), (v), Propositions~1.8 and~2.3]{DM}. Since \(L(\pc)=\infty\), there are \(a,b>0\) such that for \(i\le j\le k\),
\begin{equation}\label{eq:dm}
 \begin{split}
 D(i,k)&\asymp D(i,j)D(j,k),\qquad
 D(i,j)\ge C^{-1}(i/j)^{2-b},\\
 \pi_4(i,j)&\le C(i/j)^aD(i,j).
 \end{split}
\end{equation}
Here and below we use arms only above a fixed lattice scale. The last bound follows by substituting the arm quasi-multiplicativity relation \(\pi_4(j)/\pi_4(i)\asymp\pi_4(i,j)\) into (1.17) of \cite{DM}, with the same fixed inner radius in both one-variable probabilities. By the first two estimates and \(D\le1\), changing either endpoint of \(D\) by a bounded factor costs at most a constant.

Let \(\cF_t(z)\) denote the \(\sigma\)-field generated by edges internal to \(\Lambda_t(z)\), and \(\cF_t^{\rm out}(z)\) that generated by edges with \emph{both} endpoints outside it. If \(U,V\) are bounded real random variables measurable in \(\cF_i(z),\cF_j^{\rm out}(z)\), respectively, and \(2i\le j\), then
\begin{equation}\label{eq:relative}
 |\Cov_\phi(U,V)|\le C D(i,j)\E_\phi|U|\E_\phi|V| .
\end{equation}
For indicators this is the upper bound in \cite[(1.18)]{DM}. Integrate over levels of the positive and negative parts for the general case. Testing against indicators in any subfield \(\mathcal G\subset\cF_j^{\rm out}(z)\) gives
\begin{equation}\label{eq:conditional}
 \|\E_\phi[U\mid\mathcal G]-\E_\phi U\|_\infty
 \le C D(i,j)\E_\phi|U|.
\end{equation}
Indeed the events where the difference exceeds the right side or falls below its negative must have probability zero.

\subsection{The two cuts}

Let \(u\ge100\), \(v\ge128u\). Draw two square cuts around \(z\) near radii \(2u\) and \(v/2\), avoiding medial vertices and transverse to medial edges. For instance take integer parts plus \(1/4\), resolve turns within \(1/100\) of each midpoint and perturb the sides slightly to avoid intersections at corners. The arcs between the cuts consist of loops, arcs returning to the same cut and strands joining the two cuts. The number of joining strands is even, since each cut meets an even number of ends.

Let \(Q_z(u,v)\) be the alternating four-arm event between radii \(4u\) and \(\lfloor v/4\rfloor\), with a layer trimmed at each end to accommodate the dual lattice. Concretely one can take the ordinary annular event of \cite[Section~2.2]{DM} at \(4u+1,\lfloor v/4\rfloor-1\). For \(u\le v<128u\) let \(Q_z(u,v)\) be the whole space. The event is measurable on edges internal to \(\Lambda_v(z)\) with both ends outside \(\Lambda_u(z)\). By \eqref{eq:dm}, in both regimes,
\begin{equation}\label{eq:Q}
 \phi(Q_z(u,v))\le C (u/v)^a D(u,v).
\end{equation}

\begin{lemma}\label{lem:cuts}
If there are four or more strands joining the cuts, then \(Q_z(u,v)\) occurs. Off \(Q_z(u,v)\), completing the configuration on either side of the annulus cannot change the pairing induced on the opposite cut, almost surely for the completion towards infinity.
\end{lemma}

\begin{proof}
Follow a strand with its primal side on the left. Adjacent to each successive medial edge there is a primal vertex and a dual vertex. At a turn, consecutive vertices on either side coincide or are joined by an open bond of the corresponding type. Hence each side traces a walk, disjoint from every resolved interface. See also \cite[Lemmas~2.3 and~4.1]{Reg} for this construction.

The joining strands cut the annulus into strips. Viewed from the inner cut towards the outer cut, the colours on a fixed cyclic side of successive strands alternate. Indeed the intervals between consecutive intersections with the inner cut alternate in colour. A returning arc on that cut bounds a disk away from the other cut, and the cut interval of the disk contains only paired ends. Deleting such pairs preserves alternation. Take four consecutive strands and choose the same cyclic side of each, hence four different strips.

We give details ensuring disjointness and order when the walks return close to a cut. In each chosen strip take a thin path parallel to its strand from cut to cut. In the middle use the lattice walk on that side. To splice the two, switch at each passage of the strand through auxiliary square cuts near \(3u\) and \(3v/8\), keeping the parallel path in the end collars. On a medial edge the splice goes to its adjacent corner on the chosen side. At a turn the corner is accessible through the vertex neighbourhood or along the open diagonal joining the two corners of that colour. These connections stay on the chosen side of the resolved turns. The splices and lattice pieces are within two lattice steps of the strand, so they stay inside the original annulus. All nonlattice pieces have radius less than \(4u\) or greater than \(\lfloor v/4\rfloor\), since \(3u+2<4u\) and \(3v/8-2>v/4\). Paths in distinct strips remain disjoint, including at lattice vertices.

Erase self-intersections. Up to the first hits of the common outer buffered rim, the disjoint paths preserve the cyclic order of their starts on the inner cut. Restrict each path from its last exit through the inner buffered rim before that hit. These disjoint crossings of the same annulus preserve the order of their outer ends. The middle portions are lattice paths throughout. Taking transverse rims just inside radius \(4u\) and just outside \(\lfloor v/4\rfloor\), then trimming to boundary vertices, gives the required alternating arms.

Consequently off \(Q_z(u,v)\) at most two ends on either cut are left after the arcs returning to it have been paired. If two remain, the completion must pair them together. For completions towards infinity we use finiteness of the loops.
\end{proof}

We will use both directions of Lemma~\ref{lem:cuts}. When all edges internal to \(\Lambda_v(z)\) are retained, the conditional law of orientations in the square of radius \(u/2\) is fixed off \(Q_z(u,v)\). Conversely, retaining all edges except those internal to \(\Lambda_u(z)\) fixes the conditional law of orientations beyond \(\Lambda_v(z)\) off that event. In fact a pairing fixes which retained segments belong to the same loop and their relative traversal directions. Giving each resulting loop one fair direction then specifies the restricted law, regardless of the shape of the missing excursions.

In the second situation we also need invariance of an exterior boundary condition. Let \(K\) be a box disjoint from \(P=\Lambda_{\lfloor3v/4\rfloor}(z)\). Changing the bonds internal to \(\Lambda_u(z)\) off \(Q_z(u,v)\) preserves the partition of \(\partial K\) induced by all edges other than those internal to \(K\). It suffices to preserve the internal open partition of the perimeter vertices of \(P\), since each excursion into \(P\) can then be replaced.

To see this, thicken the vertices in \(P\) to disks and its open bonds to bands, attaching a tab to the boundary for each perimeter vertex in cyclic order. View the closed square \(P\) as a topological disk. The frontier of the thickened graph in this disk consists of the medial arcs and closed curves, up to deformation in the fixed perimeter collar. The pairing on the outer cut extends through this collar to the same pairing at the tabs. Noncrossing arcs with given boundary pairing determine which boundary intervals lie in each complementary component, by cutting successively along the arcs. Closed interior curves cannot separate any two tabs, which are outside all of them. Thus the primal components meeting the tabs give the same partition. The convention at a corner and the omission of outward bonds are the same in both collars.

\subsection{Two loops meeting both squares}

For the rest of the proof let \(s,n,x,y\) be as in Proposition~\ref{prop:patch}, and set
\begin{equation}\label{eq:L}
 L=2^Js=\max\{2^js:j\ge0,\ 2^js\le n/128\},\qquad d=D(s,L).
\end{equation}
Then \(J\ge1,\ n/256<L\le n/128\), so \(d\asymp D(s,n)\). A loop meeting both squares of radius \(s/2\) must go out and return across the annulus at each end with \(u=s,v=L\), whenever \(L\ge128s\). Two such loops give four joining strands at each end. Thus the event in \eqref{eq:two} implies \(Q_x(s,L)\cap Q_y(s,L)\), also when the latter events are certain. By \eqref{eq:relative} at radii \(L,4L\) about \(x\), and by \eqref{eq:Q},
\begin{equation}\label{eq:joint}
 \phi(Q_x(s,L)\cap Q_y(s,L))
 \le C\phi(Q_x(s,L))\phi(Q_y(s,L))\le C d^2 .
\end{equation}
This proves \eqref{eq:two}.

\section{Covariance after averaging the orientations}\label{sec:cov}

We prove Proposition~\ref{prop:patch}. Each of \(A,B\) may depend on bonds near the opposite square. At the first square we condition on increasingly large interiors. Then, at the opposite square, we condition on decreasing exteriors. In the second step we must retain the small bound gained in the first.

\subsection{The first square}

Write \(X=A\) or \(B\), \(z\) for its centre, and \(Y,w\) for the other variable and centre. For \(s\le t\le L\) put \(X_t=\E_\phi[X\mid\cF_t(z)]\), and similarly \(Y_t\) at \(w\). By the first use of Lemma~\ref{lem:cuts},
\begin{equation}\label{eq:tail}
 |X-X_t|\le 2\ind_{Q_z(s,t)}.
\end{equation}
Expand \(X_L\) as \(X_s\) plus the increments \(V_t=X_{2t}-X_t\) for \(t=s,2s,\ldots,L/2\). Count \(X_s\) as a separate term at \(t=s\). Each term is \(\cF_{2t}(z)\)-measurable, bounded by two and zero off \(Q_z(s,t)\), since there \(X\) is already determined. In particular,
\begin{equation}\label{eq:V}
 \E_\phi|V_t|\le C(s/t)^aD(s,t).
\end{equation}

Let \(\mathcal E_z\) be generated by all edges except those internal to \(\Lambda_{8L}(z)\), including bonds leaving that box. For either \(U=X\) or \(U=X-X_L\) set
\[
 W=\E_\phi[U\mid\mathcal E_z]-\E_\phi U .
\]
Then
\begin{equation}\label{eq:W}
 m:=\|W\|_\infty\le C d.
\end{equation}
Indeed \(\mathcal E_z\subset\cF_{4L}^{\rm out}(z)\). By \eqref{eq:conditional} and \eqref{eq:V} the contribution of each \(V_t\) to the centred conditional expectation is at most
\[
 C D(2t,4L)(s/t)^aD(s,t)\le C d(s/t)^a .
\]
The dyadic sum is bounded by \(Cd\). For the remainder \(X-X_L\), apply \eqref{eq:conditional} to the \emph{local} majorant in \eqref{eq:tail}. Its conditional and unconditional means are at most \(C\phi(Q_z(s,L))\le C(s/L)^a d\).

\subsection{The opposite square}

For either choice of \(W\) we claim
\begin{equation}\label{eq:second}
 |\Cov_\phi(W,Y_L)|\le C m d .
\end{equation}
The key is that changing only the edges internal to \(\Lambda_u(w)\), \(s\le u\le L\), leaves \(W\) unchanged off \(Q_w(u,8L)\). Indeed the spatial Markov formula \cite[Section~2.1]{DM} for \(\E_\phi[U\mid\mathcal E_z]\) sums over all fillings of \(K=\Lambda_{8L}(z)\). To see this formula in the plane, first test it in a larger free box against an exterior cylinder function. Restrict the exterior connections of \(\partial K\) to distance \(R\). An error requires an arm from one of the finitely many boundary vertices to that distance. Take the box limit at fixed \(R\), then let \(R\) grow. The error vanishes by \cite[Proposition~2.2]{DM}, and cylinder functions determine the exterior law.

The partition of \(\partial K\) determining the weights is unchanged by the perimeter argument above, as \(K\) is disjoint from \(\Lambda_{6L}(w)\). For each filling, the exterior orientation law seen from \(w\) fixes \(X\) at \(z\), and \(X_L\) depends on the filling alone. All these comparisons can be made on one full-measure set. The conditional open probability of a single bond is \(1/3\) or \(2/3\), according as its ends are disconnected or connected without it, so every finite filling has positive conditional probability.

Let \(\mathcal G_u\) be generated by all edges except those internal to \(\Lambda_u(w)\), and put \(W_u=\E_\phi[W\mid\mathcal G_u]\). The invariance just proved and the measurability of the exceptional event give
\[
 |W-W_u|\le 2m\ind_{Q_w(u,8L)} .
\]
Thus the term \(W-W_s\) contributes at most \(Cmd\) to \eqref{eq:second}, by \eqref{eq:Q} and \(|Y_L|\le1\). Expand \(W_s\) into \(T_u=W_u-W_{2u}\) for \(u=s,2s,\ldots,L/2\) and \(T_L=W_L\). Each \(T_u\) is measurable in \(\cF_{\lfloor u/2\rfloor}^{\rm out}(w)\), bounded by \(2m\) and zero off \(Q_w(2u,8L)\). Indeed on the complement \(W=W_{2u}\), and that complement belongs to \(\mathcal G_{2u}\subset\mathcal G_u\). At \(u=L\) the event is certain. Hence
\begin{equation}\label{eq:T}
 \E_\phi|T_u|\le C m (u/L)^aD(u,L).
\end{equation}

Pair \(T_u\) with each term \(V_t\) of the expansion of \(Y_L\) at \(w\), including the initial term. If \(u\ge8t\), then \(\lfloor u/2\rfloor\ge4t\). By \eqref{eq:relative}, \eqref{eq:V}, \eqref{eq:T} and \eqref{eq:dm},
\[
 |\Cov_\phi(T_u,V_t)|
 \le C m (u/L)^a(s/t)^aD(u,L)D(t,u)D(s,t)
 \le C m d (u/L)^a(s/t)^a .
\]
Both geometric weights have bounded dyadic sums.

For \(u<8t\), the product \(\E_\phi|T_u|\E_\phi|V_t|\) is at most \(Cmd(s/L)^a\). Indeed \(D(s,t)D(u,L)\le Cd\), since for \(u\le t\) the product is comparable to \(dD(u,t)\), while for \(t<u<8t\) it is comparable to \(d/D(t,u)\) and \(D(t,u)\) is bounded below.

The joint absolute mean has the same bound. For \(u<16s\) use \eqref{eq:T} and \(|V_t|\le2\). Otherwise put \(h=\lfloor u/8\rfloor\), so \(2s\le h\le t\). Here \(V_t\) is an increment, and it vanishes off \(Q_w(s,h)\), since \(Y\) is then determined at radius \(h\). The event \(Q_w(2u,8L)\) only uses edges outside \(\Lambda_u(w)\). By \eqref{eq:relative} applied at \(h,u\),
\[
 \begin{split}
 \E_\phi|T_uV_t|
 &\le 4m\phi\big(Q_w(s,h)\cap Q_w(2u,8L)\big)\\
 &\le C m (s/h)^a D(s,h)(u/L)^a D(u,L)
 \le C m d(s/L)^a .
 \end{split}
\]
The last step uses \(D(h,u)\ge C^{-1}\). The sum over all \(u<8t\) therefore costs at most \(Cmd(J+2)^2 2^{-aJ}\), bounded by \(Cmd\). This proves \eqref{eq:second}.

\subsection{Putting the estimates together}
By bilinearity,
\[
 \Cov_\phi(A,B)=\Cov_\phi(A,B_L)+\Cov_\phi(A_L,B-B_L)
                +\Cov_\phi(A-A_L,B-B_L).
\]
In the first term, \(B_L\) is \(\mathcal E_x\)-measurable, so we may replace \(A\) by its centred conditional expectation there. In the second, project \(B-B_L\) onto \(\mathcal E_y\) in the same way. Both terms are \(O(d^2)\) by \eqref{eq:W} and \eqref{eq:second}. For the last covariance use \eqref{eq:tail} at both ends and \eqref{eq:joint} for the joint and product bounds. Since \(d\asymp D(s,n)\), this proves Proposition~\ref{prop:patch}. \qed

\appendix
\section{The six-vertex input at \texorpdfstring{\(c=2\)}{c = 2}}\label{app:sources}

We use Theorem~2.8 of the preprint \cite{DKLM} in the form \eqref{eq:gff}. Since the value of the variance matters to the power of \(\eta\), we give the references for this endpoint and detail the half-line estimate in the computation of the variance. We use the numbering of version~1 of \cite{DKLM} throughout this appendix.

\paragraph{The plane identity.}
For finitely supported real face masses \(m_F\) of sum zero, the orientation representation gives
\[
 \E\exp\left(\ii\sum_F m_F h(F)\right)
 =\E_\phi\prod_\ell\cos\left(\sum_{F\ {\rm inside}\ \ell}m_F\right).
\]
Indeed a separating loop contributes a signed unit jump, and only finitely many loops can separate two faces of the support, as seen by joining the faces along finitely many paths. For a density take the mass of each whole half-open face. The rounding of the interface at a vertex serves only to decide which faces it encloses. This gives (18) of \cite{DKLM} with \(\arccos(\sqrt q/2)=0\). The identification with the balanced plane law and the jump convention are in \cite[Lemmas~3.2, 3.4 and (3.1)]{Reg}.

\paragraph{Symmetry and regularity.}
For the symmetry used in Theorem~4.1 at \(c=2\), see \cite[Section~16, Theorem~16.1]{OAI}. It applies to every even order, uniformly on compact sets of distinct endpoints and over plane isometries. Odd products of differences have mean zero by reversal. For the coupling in Lemma~16.4 there, the relevant part of the rotational invariance argument \cite[Section~3.6]{DKKMO} is the matching of individual loops preserving their crossing words with respect to marked clusters. See \cite[Sections~2--9, especially Section~7 and Theorem~9.1]{Angles} for the coupling at fixed angles and the identity of the linear maps. Corollary~16.5 of \cite{OAI} states \eqref{eq:gff} by application of \cite{DKLM}. For Theorems~4.5 and~4.8 and Corollaries~4.6 and~4.7 at these weights, see the loop proofs in \cite[results~1--4]{Reg}.

\paragraph{Gaussian subsequences.}
We record two choices in Sections~6--8 of \cite{DKLM}. In Step~2 of Lemma~6.4, for \(\beta=\pi/(2\ell)\ge\alpha\) and \(\alpha\le1/40\), take the largest even \(k\le1/(4\alpha)\). Then \(k\ge1/(8\alpha)\) and \(8k\ge2/\alpha-16\ge\pi/(2\alpha)\ge\ell\), as needed for (35). For \(1/40<\alpha<1/16\) split at \(1/40\) and use (i) on the remaining bounded number of dyadic pieces, since \(\alpha/\beta\ge1/(40\pi)\). For \(\beta<\alpha\) the piece up to \(\beta\) is covered by the equal-scale case, and (i) costs \(O(1+\log(\alpha/\beta))\) on the remaining pieces, bounded by any positive power of \(\alpha/\beta\) up to a constant. In Lemma~7.4, (149)--(151), take shifts \(2\lfloor\lambda/(2\delta_n)\rfloor\). This changes positions by \(O(\delta_n)\), harmless by equicontinuity. For a transfer eigenvalue \(v\in[-1,1]\) use the spectral coordinate \(-\log|v|/\delta_n\) in \([0,\infty]\), sending zero to infinity. Even powers give the Laplace kernel at times tending to \(\lambda>0\), uniformly on this compactification. Thus the total variation bound (150) suffices also for negative eigenvalues.

The variance in a Gaussian subsequence is positive. Take differences \(h(u_i)-h(u_i')\), \(i=1,2\), with \(|u_1-u_2|=r\) small and all other distances of order one. Their covariance counts loops separating both pairs, with a sign according to the sides of the endpoints. A negative term separates \(u_1,u_2\) and surrounds a distant primed point, so its loop goes from distance \(O(r)\) to a fixed distance. The expected number is bounded by \cite[Lemma~4.2]{Reg}. In each of order \(\log(1/r)\) disjoint annuli between \(2r\) and a small fixed radius about \(u_2\), a dual-open circuit inside an open circuit gives a distinct positive loop. Use two successive subannuli of ratio two and the critical crossing bound uniform in boundary conditions \cite[Section~2.2]{DM}, conditioning on the first subannulus for the second. Each probability is bounded below for mesh small at fixed \(r\). Thus the limiting covariance is at least \(c'\log(1/r)-C\).

For the identification in Theorem~4.3, the convergence used in Lemmas~25.6--25.7, (459) and (469), is convergence of finite families of pairings as in Definition~2.7(ii), furnished by Theorem~8.1. The flip estimate (468) is separate. For the circle just before (468), use radius \(\alpha r/(2\delta_n)\) at fixed \(r>0\), so it lies inside the hole in (462) even after rounding. The rescaled circle measure has finite logarithmic energy. Its average of the harmonic function in the hole equals the value at the centre, as required in (469). The variational estimate and the splitting of ridges in Proposition~25.1 and Lemma~26.4 can be taken from \cite[supplement, Sections~C--F, Propositions~C.1 and~C.2]{Nesting}. Both include \(c=2\). In particular the choice in (527) uses the circuit cost \(-\log c_1\) of Proposition~C.2, as detailed at the end of that supplement.

\paragraph{The variance multiplier.}
Here are details of the reduction to (412) at anisotropy \(-1\). Write \(\mathfrak f(s)\) for the free energy of \cite[(25)]{DKLM} at slope \(s=1-2m\ge0\). With \(I\) the imbalance in one column of length \(L\), the slope in the event in (25) is \(I/L\), or equivalently the total imbalance \(MI\) divided by \(ML\). The logarithm of the probability still has prefactor \(1/(ML)\). Thus the number of right arrows per column is \(L/2-\lfloor Ls/2\rfloor\). Use the Bethe cutoff \(Q=Q(m)\) of \cite[(16), (23), (60) and Appendix~A.2]{Free}, with \(a=b=1,\ c=2\), so \(\theta=\pi/2\). The thermodynamic limit at fixed slope precedes \(m\uparrow1/2\), or \(Q\to\infty\). Write \(\rho_Q(x)=\rho(x\mid Q)\), \(\rho_\infty(x)=1/(2\cosh\pi x)\), and \(R\) for the even resolvent kernel. Then
\[
 \rho_Q(x)=\rho_\infty(x)+\int_{|y|>Q}R(x-y)\rho_Q(y)\,\dd y,\qquad
 \widehat R(t)=\frac1{1+\ee^{|t|}},
\]
where \(\widehat g(t)=\int\ee^{-\ii tx}g(x)\,\dd x\). Here \(R\ge0\), \(\int R=1/2\) and \(R(x)=O((1+x^2)^{-1})\) by \cite[Table~3 and Remark~24.2]{DKLM}. On the positive half-line put
\[
 (Mg)(x)=\int_0^\infty R(x-y)g(y)\,\dd y,\qquad
 (N_Qg)(x)=\int_0^\infty R(2Q+x+y)g(y)\,\dd y .
\]
Their \(L^1\) operator norms satisfy \(\|M\|\le1/2\) and \(\|N_Q\|\le\int_{2Q}^\infty R=O(1/Q)\). Let \(T=\ee^{-\pi x}+MT\) on this half-line as in (411). By evenness,
\[
 a_Q(x):=\ee^{\pi Q}\rho_Q(Q+x)
 =\ee^{-\pi x}+O(\ee^{-2\pi Q-3\pi x})+\big[(M+N_Q)a_Q\big](x).
\]
Subtracting the equation for \(T\) and absorbing the term in \(a_Q-T\) gives
\[
 \|a_Q-T\|_1\le
 \frac{O(\ee^{-2\pi Q})+\|N_Q\|\|T\|_1}{1-\|M\|-\|N_Q\|}=O(1/Q).
\]
Integrate the equation for \(\rho_Q\), using \(\int_{-Q}^Q\rho_Q=m\) and \(\int\rho_\infty=1/2\). This yields
\[
 \tfrac12-m=\int_Q^\infty\rho_Q(x)\,\dd x
 =\ee^{-\pi Q}\left(\int_0^\infty T(x)\,\dd x+o(1)\right).
\]

For the other integral, let \(\mathcal L(x)=\frac12\log(1+x^{-2})\) and \(G=\mathcal L-R*\mathcal L\). Equation (60) of \cite{Free} and the resolvent equation give
\[
 \mathfrak f(0)-\mathfrak f(s)
 =\int_\R \mathcal L\rho_\infty-\int_{-Q}^Q\mathcal L\rho_Q
 =2\int_Q^\infty G(x)\rho_Q(x)\,\dd x .
\]
By \cite[Appendix~A.2]{Free}, \(\widehat G(t)=\pi\tanh(t/2)/t\). For \(x\ge1\), shifting the inverse Fourier contour to imaginary part \(\beta\in(\pi,3\pi)\) gives
\(G(x)=2\ee^{-\pi x}+O(\ee^{-\beta x})\). Indeed the residue of \(\widehat G\) at \(\ii\pi\) is \(-2\ii\), the vertical ends vanish by the \(O(1/|t|)\) bound, and on the shifted line integration by parts uses an integrable derivative. Hence
\[
 \mathfrak f(0)-\mathfrak f(s)
 =4\ee^{-2\pi Q}\left(\int_0^\infty\ee^{-\pi x}T(x)\,\dd x+o(1)\right).
\]
Dividing by \(s^2\) gives the ratio in \cite[Lemma~24.3, (416)]{DKLM}, equal to \(\pi/4\) at \(\zeta=0\). Thus the second derivative in Theorem~4.4 is \(-\pi/2\), and (26) identifies the variance multiplier of every Gaussian subsequence as \(2/\pi\).

\end{document}